\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,longtable}
\usepackage[authoryear,round]{natbib}
\PassOptionsToPackage{hyphens}{url}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{fancyhdr}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Span}{\operatorname{span}}

\newcommand{\Sone}{\mathcal S_1}
\newcommand{\HS}{\mathrm{HS}}

\newcommand{\qdet}{\operatorname{qdet}}
\newcommand{\rconv}{\operatorname{rconv}}
\newcommand{\workbenchurl}{https://github.com/KokunoYumeto/schemes-and-moduli-workbench}
\newcommand{\recordurl}{https://github.com/KokunoYumeto/mathematics-workbenches}
\newcommand{\originalsourceurl}{https://github.com/homeowmorphism/riemann-hypothesis-original/blob/40e56bab026552e089d7afcfeff08d2defb9c005/src}
\title{A single convolution model from Alp\"oge's Bessel identities realizes every summable spectrum, and its natural boost action is mixing\thanks{AI-produced. The results were found, proved and written by a run of GPT-6 Astra (OpenAI), ChatGPT Pro
mode and checked before posting by Claude Opus~5.5 (Anthropic) at effort max; the abstract, the opening and the closing note were rewritten by Claude Fable~5.2 (Anthropic) at effort max; see the closing paragraph for
who proved, wrote and checked what. No human has checked this text. To the extent that any rights exist in it,
they are dedicated to the public domain under CC0~1.0.}}
\author{}
\date{Version 3, 6 December 2026 (first version: 30 November 2026)}
\begin{document}
\maketitle
\begin{abstract}
We determine the positive operators furnished by Alp\"oge's period
identities and the additional conditions needed for an arithmetic
determinant, that is, for a positive operator with the xi determinant.
The identities provide signed Gram determinants, normalized
Bessel maps and convolution projections, while Grothendieck's Fredholm
theory explains when finite operators have a meaningful determinant
limit. The signed Gram scalar is nonnegative but fails positive definiteness
as a kernel; its normalized negative-line transform is the known Berezin
kernel. Finite positive period sums admit a trace-class continuation
exactly when their squared vector norms are summable in one Hilbert
space. With the original analytic Bessel identities as explicit inputs,
one fixed convolution model realizes every summable diagonal spectrum.
The natural boost action is nevertheless mixing and cannot realize the
arithmetic pure-point flow. Exact weighted path counts and a Frobenius
example distinguish finite determinants, positivity and the spectral
information required by Riemann's xi function. Alp\"oge's
zero-location theorem now makes the chosen xi spectrum positive; the
Bessel identities and decay assumptions remain explicit.
This text was
produced and reviewed by GPT-6 Astra (OpenAI), ChatGPT Pro mode;
no human has checked it.
\end{abstract}

\section{Positive operators and the determinant question}

Do finite Fourier matrices, signed period
identities or normalized Bessel convolutions identify a positive operator
with the xi determinant? Each construction has precise content; the
passage between them requires additional identities, and we say which.
The xi determinant and its arithmetic cosine kernel are normalized in
Theorems~A and~B of our paper on Riemann's xi function \citep{VolumeXV},
the xi paper below. The ordinary Hilbert-space Fredholm determinant and
Lidskii's trace formula, in the form used here, are Theorem~A of our paper
on Lidskii's trace formula \citep{VolumeXIV}, the trace paper below; they rest on
\citet{Groth1956Fredholm} and \citet{Simon1977}. The question continues the
discussion of the trace formula in Grothendieck's undated notes on trace and
determinant, kept in the Montpellier archive (cote~1).

Throughout, we use Alp\"oge's theorem of 20 November 2026, announced
with Claude, that the nontrivial zeta zeros, and the zeros in the
critical strip of every Dirichlet $L$-function, lie on the critical
line. The public statements \texttt{riemannHypothesis} and
\texttt{LFunction\_eq\_zero\_re} and their external kernel and
statement checks are recorded by
\citet{Sutherland2026OriginalRH,Rubinstein2026OriginalGRH}.
Consequently the xi positivity and arithmetic pure-point conclusions
below are unconditional as of 2 December 2026. This removes no
hypothesis concerning Schur orthogonality, Bessel maps, convolution,
measurability or decay, and gives no claim about general Hecke or
automorphic functions or simplicity of zeros.

All Hilbert spaces are complex and their inner products are
conjugate-linear in the first variable. An operator is positive when it
is bounded, self-adjoint and nonnegative. Write $\Sone$ for the
trace-class ideal, $\|T\|_1=\Tr|T|$, and
$aa^*v=\langle a,v\rangle a$. Determinants mean
$\det(I-wT)$, with algebraic eigenvalue multiplicities.
A kernel $K$ is positive definite when every finite matrix
$[K(x_i,x_j)]$ is positive semidefinite; this permits zero eigenvalues.
A real symmetric kernel is conditionally negative semidefinite when
$\sum_{i,j}c_ic_jK(x_i,x_j)\leq0$ for all real $c_i$ of sum zero.

For comparison with the arithmetic problem, put
\[
 \xi(s)=\tfrac12s(s-1)\pi^{-s/2}\Gamma(s/2)\zeta(s),\qquad
 \Xi(t)=\xi(\tfrac12+it),\qquad
 G(w)=\Xi(\sqrt w)/\Xi(0).
\]
The evenness of $\Xi$ makes $G$ entire. The classical product and zero
count imply that it has infinitely many zeros. Theorem~A of the xi paper
gives $B=\operatorname{diag}(\gamma_j^{-2})\in\Sone$ with
$\det(I-wB)=G(w)$, taking one zero of $\Xi$ from each signed pair,
with full multiplicity. The proved zero-location theorem gives
$B\geq0$; no simplicity assumption is needed.
These facts are inputs here, not consequences of the period identities.

\subsection{Finite paths and signed Gram forms}

\begin{maintheorem}[Weighted quadratic paths]\label{theorem-finite-paths}
Let $q$ be a prime power, $\psi$ a nontrivial additive character of
$\mathbb F_q$, $h\in\mathbb F_q^\times$, and
$t:\mathbb F_q\to[0,\infty)$. For $k\geq1$ set
\[
 \begin{gathered}
 Q_k(x)=\sum_{i=1}^{k-1}x_ix_{i+1},\qquad
 S_k(h)=\sum_{x\in\mathbb F_q^k}\prod_i t(x_i)\psi(hQ_k(x)),\\
 N_k=\sum_{Q_k(x)=0}\prod_i t(x_i),\qquad M=\sum_x t(x).
 \end{gathered}
\]
Put $D=\operatorname{diag}(t)$, $a_x=\sqrt{t(x)}$,
$K_h(x,y)=\psi(hxy)$, $A=D^{1/2}K_hD^{1/2}$ and $P=aa^*$.
Then
\begin{align}
 S_k(h)&=a^*A^{k-1}a=\Tr(A^{k-1}P),\label{eq-path-moment}\\
 \Tr A^k&=\sum_{x_1,\ldots,x_k}\prod_i t(x_i)
 \psi\!\left(h\left(\sum_{i<k}x_ix_{i+1}+x_kx_1\right)\right),\label{eq-cycle-moment}\\
 \sum_{k\geq1}S_k(h)z^{k-1}
 &=-\left.\partial_u\log\det(I-zA-uP)\right|_{u=0}
 \quad\text{for small }z.\label{eq-inserted-determinant}
\end{align}
With counting-measure norms, for $k\geq2$,
\begin{equation}\label{eq-path-bound}
 qN_k=M^k+R_k,\qquad
 |R_k|\leq(q-1)q^{(k-1)/2}\|t\|_2^2\|t\|_\infty^{k-2}.
\end{equation}
The constant is attained for $t=1$ and every odd $k\geq3$.
At $k=2$ the zero exponent is interpreted as one, also when $t=0$.

For the cyclic ring $\mathbb Z/q\mathbb Z$, $q\geq2$, using
$\psi_h(x)=e^{2\pi ihx/q}$, the corresponding valid bound is
\begin{equation}\label{eq-composite-bound}
 |R_k|\leq q^{(k-1)/2}\|t\|_2^2\|t\|_\infty^{k-2}
 \sum_{h=1}^{q-1}\gcd(h,q)^{(k-1)/2},\qquad k\geq2.
\end{equation}
The field bound fails for $q=4$, $t=1$, $k=3$ on this ring;
the formula in \eqref{eq-path-bound} also fails at $k=1$ for some
nonnegative weights over a prime field.

For $q=3$, $h=1$, $t=1$ and specifically
$\psi(x)=e^{2\pi ix/3}$, $K_h$ has eigenvalues
$\sqrt3,-\sqrt3,i\sqrt3$, whereas
$S_3=9$, $\Tr K_h^2=3$ and $\Tr K_h^3=-3i\sqrt3$.
It is not self-adjoint and no nonzero complex scalar multiple is
positive. For the conjugate character the imaginary eigenvalue and
the last trace are conjugated.
\end{maintheorem}

The insertion $P$ in \eqref{eq-path-moment} matters: an open path
does not acquire the closing edge merely by writing a trace.
This gives a precise finite obstruction to a proposed identification,
without excluding other positive models.

For the next theorem, let $r,k\geq0$, $q=r+1$, and let
$h(u,v)=u^*Hv$ be a nondegenerate Hermitian form of signature
$(r+k,r+1)$ on $\mathbb C^{2r+k+1}$. Let $E,F$ have $r$
linearly independent columns, and assume
\begin{equation}\label{eq-gram-hypotheses}
 E^*HE=F^*HF=0,\quad E^*Hz=0,\quad F^*Hy=0,\quad
 h(z,z)=-T<0,\quad h(y,y)=-T'<0.
\end{equation}
Define
\[
 \begin{gathered}
 C=E^*HF,\quad b=E^*Hy,\quad c=z^*HF,\quad d=z^*Hy,\\
 Z=\begin{pmatrix}C&b\\c&d\end{pmatrix},\qquad
 S=|\det Z|^2-TT'|\det C|^2.
 \end{gathered}
\]
The empty matrix is invertible with determinant one.

\begin{maintheorem}[The positive geometry of the signed scalar]
\label{theorem-signed-gram}
Under \eqref{eq-gram-hypotheses}, with $X=[E,z,F,y]$ and
$M_X=X^*HX$,
\begin{equation}\label{eq-signed-gram}
 S=(-1)^q\det M_X\geq0.
\end{equation}
If $M_X$ is nonsingular its signature is $(q,q)$ and
$S=\prod_j|\lambda_j(M_X)|>0$; otherwise $S=0$.
On the chart $\det C\ne0$, put
\[
 \begin{aligned}
 U&=\operatorname{im}E+\operatorname{im}F,&
 x&=z-E(C^*)^{-1}c^*,\\
 y_0&=y-FC^{-1}b,&s&=d-cC^{-1}b,\\
 V_+&=U^\perp\cap x^\perp,&p&=y_0+(s/T)x.
 \end{aligned}
\]
Then $V_+$ is positive definite of dimension $k$, $p\in V_+$, and
\begin{equation}\label{eq-projection-norm}
 S=|\det C|^2T\,h(p,p)
   =\|\sqrt T(\det C)p\|_{V_+}^2.
\end{equation}
For $\det C=0$, $S=|\det Z|^2$ directly. These assertions include
$r=0$; for $k=0$ the scalar is always zero.

The signed exterior form $(-1)^qh^{[2q]}$ is positive on each
nonsingular determinant line $\Lambda^{2q}(\operatorname{im}X)$.
On the full ambient $\Lambda^{2q}\mathbb C^{2r+k+1}$ it is indefinite
for $k\geq2$, a positive line for $k=1$, and a form on the zero
space for $k=0$. A nonzero wedge with singular Gram matrix is null.

Nevertheless, for $r=0$, $k=2$, $H=\operatorname{diag}(1,1,-1)$,
the kernel
\[
 K(z,z')=|h(z,z')|^2-1,\qquad h(z,z)=h(z',z')=-1,
\]
is neither positive definite nor conditionally negative semidefinite.
The same holds for
$(|h(z,z')|^2-T(z)T(z'))/(T(z)T(z'))$ on negative vectors.
These kernels are neither squared Hilbert distances nor pointwise
limits of positive definite kernels.
On $U(2,1)$, with $z_0=(0,0,1)^T$,
$F(g)=|h(z_0,gz_0)|^2-1$ fails positive type. It cannot equal
$\Tr(A\pi(g))$ for a unitary representation $\pi$ and a positive
$A\in\Sone$, or a pointwise limit of positive-type functions.
\end{maintheorem}

Alp\"oge's \texttt{GGram} and \texttt{GNonneg} are the original
determinant and nonnegativity statements
\citep{Alpoge2026OriginalLean}. The proof of
\texttt{gNonneg\_of}, lines 302--397 of the public
\texttt{GNonneg} module, already obtains balanced inertia and the
product of absolute eigenvalues. That mechanism is credited to the
source. Theorem~\ref{theorem-signed-gram} states its linear-algebra
form, gives the explicit projection norm, and determines which
kernel and exterior-space interpretations it permits.

\subsection{Two positive constructions}

\begin{maintheorem}[The Berezin transform and finite measures]
\label{theorem-berezin-measure}
Let $k\geq1$, $h$ have matrix $\operatorname{diag}(I_k,-1)$,
and $T(z)=-h(z,z)>0$. For every $a>0$,
\begin{equation}\label{eq-berezin}
 F_a([z],[z'])=
 \left(\frac{T(z)T(z')}{|h(z,z')|^2}\right)^a
 =\frac{(1-\|x\|^2)^a(1-\|y\|^2)^a}
 {|1-\langle x,y\rangle|^{2a}}
\end{equation}
is a well-defined continuous $U(k,1)$-invariant positive definite
kernel on negative projective lines, identified with the ball
$\mathbb B^k$ by $[z]=[(x,1)]$. It has diagonal one.
There is an explicit continuous unit-vector feature map
$x\mapsto v_x$ into a separable Hilbert space $\mathcal H_a$.

For every finite positive Radon measure $\nu$ on $\mathbb B^k$,
\[
 T_{a,\nu}=\int_{\mathbb B^k}v_xv_x^*\,d\nu(x)
\]
is a Bochner integral in $\Sone$, is positive, has trace
$\nu(\mathbb B^k)$, and is a trace-norm limit of finite positive
rank-one sums in $\mathcal H_a$. Its determinant is
\begin{equation}\label{eq-measure-fredholm}
 \det(I-wT_{a,\nu})=
 \sum_{n=0}^\infty\frac{(-w)^n}{n!}
 \int_{(\mathbb B^k)^n}\det[F_a(x_i,x_j)]\,d\nu^n,
\end{equation}
with absolute locally uniform convergence. For
$\nu=\sum_{j=1}^N b_j\delta_{x_j}$, $b_j\geq0$, it equals
\[
 \det[\delta_{ij}-w\sqrt{b_ib_j}F_a(x_i,x_j)]_{i,j=1}^N.
\]
Zero measures, zero weights, repeated points and rank deficiency
are allowed.
\end{maintheorem}

The positivity in \eqref{eq-berezin} is known: this is exactly
Neretin's normalized Berezin kernel $M_\theta$ with $\theta=2a$
\citep[\S\S3.2--3.3]{Neretin2001}. His holomorphic monomial
expansion in \S3.4, equations (3.4)--(3.5), gives the feature
coordinates used below. The finite-measure formulation records the
operator, its trace norm and its determinant in that same space.
There is no zero data in the construction, and positivity alone
does not identify the determinant with $G$.

\begin{maintheorem}[Period frames and continuation]
\label{theorem-period-frames}
Let $W$ be a Hilbert space. For each $j$, let $l_j$ be a map into
$W$, let $d_j>0$, and suppose an operator-valued expression obeys
\[
 \operatorname{be}_j(x,v)\eta
   =\langle l_j(v),\eta\rangle l_j(x)
\]
on two specified vector domains. Choose $v_j$ in their intersection,
$t_j\geq0$, and $a_j=\sqrt{t_jd_j}\,l_j(v_j)$. For finite $I$,
\begin{align}
 A_I&=\sum_{j\in I}t_jd_j\operatorname{be}_j(v_j,v_j)
       =\sum_{j\in I}a_ja_j^*\geq0,\quad
 \Tr A_I=\sum_{j\in I}\|a_j\|^2,\label{eq-period-frame}\\
 \det_W(I-wA_I)&=\det_{\mathbb C^I}
     (I-w[\langle a_i,a_j\rangle])
     =\sum_{J\subset I}(-w)^{|J|}
       \left\|\bigwedge_{j\in J}a_j\right\|^2.\label{eq-frame-minors}
\end{align}
For a countable family in one common Hilbert space, including one
obtained by specified compatible isometric embeddings, the partial
sums converge in trace norm if and only if
\begin{equation}\label{eq-exact-frame-gate}
 \sup_N\Tr A_{\{1,\ldots,N\}}<\infty
 \quad\Longleftrightarrow\quad
 \sum_jt_jd_j\|l_j(v_j)\|^2<\infty.
\end{equation}
The limit $A\geq0$ has
\[
 \Tr A=\sum_j\|a_j\|^2,\qquad
 \|A-A_{\{1,\ldots,N\}}\|_1=\sum_{j>N}\|a_j\|^2,
\]
and its determinants are the locally uniform limits of the finite ones.

If $W$ has fixed finite dimension $d$, every such determinant and
every locally uniform limit of them has degree at most $d$.
A family with integer shifts $\nu\in\mathbb Z^n$ satisfying
$\sum_i|\nu_i|\leq q_0$ and fixed finite parameters
$100(q_0+1)\leq ga,h$ cannot have $q_0\to\infty$ with those
parameters fixed.
An identity
$d_j\int\|l_j(\sigma_j(g)v)\|^2\,d\nu(g)=\|v\|^2$
alone bounds neither arbitrary point values nor their weighted sum.
Positive $d_I$ likewise do not make coefficients
$\epsilon_I\kappa_{1,I}\overline{\kappa_{0,I}}d_I$,
$\epsilon_I\in\{1,-1\}$, positive Gram minors, even when the two
$\kappa$ factors coincide.
\end{maintheorem}

The rank-one premise is Alp\"oge's \texttt{IsBeL}, with the first
vector in the smooth domain and the second in the distinguished
domain; setting them equal requires both memberships. His
\texttt{exists\_family\_functionals} and
\texttt{bessel\_functional\_l2\_bound\_and\_isometry}
retain their finite targets, numerical cutoff and representation
hypotheses. The latter gives an integrated inequality; equality
also requires the stated nonvanishing condition.
The continuation criterion \eqref{eq-exact-frame-gate} is an
additional assertion about a common space and a summable family.

\subsection{One convolution space and its natural action}

We make the analytic input to the next result explicit.
Let $G=U(H)$ for a Hermitian matrix of signature $(r+k,r+1)$,
$k\geq1$, with an orthogonal coordinate decomposition
\begin{equation}\label{eq-boost-block}
 H=\operatorname{diag}(1,-1)\oplus H_{\mathrm{rest}}.
\end{equation}
Let $\sigma$ be a strongly continuous irreducible unitary
representation on a complete Hilbert space $H_\sigma$,
$\|w_0\|=1$, and
$D=\Span\{\sigma(g)w_0:g\in G\}$. Let $\mu_G$ be a nonzero
sigma-finite left-invariant Borel measure on $G$, $d>0$, and assume
Schur orthogonality, including integrability:
\begin{equation}\label{eq-schur}
 \int_G\langle v,\sigma(g)u\rangle
  \overline{\langle v',\sigma(g)u'\rangle}\,d\mu_G(g)
   =d^{-1}\langle u',u\rangle\langle v,v'\rangle
 \quad(u,u',v,v'\in H_\sigma).
\end{equation}
Let $W_p$ be finite dimensional, let $\nu$ be a sigma-finite
measure on $G$, and let $l:D\to W_p$ be a map. No global boundedness
or linearity of this point-evaluation map is assumed.
Suppose $f_u(x)=l(\sigma(x)u)$ has measurable representatives in
$L^2(\nu;W_p)$ and belongs to a vector space of functions
$\mathcal D$. Let $\mathcal B$ be the closure of the classes of
$\mathcal D$ in this $L^2$ space. The first analytic input is
\begin{equation}\label{eq-mixed-bessel}
 d\int_G\langle f_v(x),f_u(x)\rangle\,d\nu(x)
   =\langle v,u\rangle,\qquad u,v\in D.
\end{equation}
The second is the integrable convolution identity, for every unit
$u\in D$, every $W\in\mathcal D$, and $y\in G$:
\begin{align}
 (\rconv(e_u)W)(y)
 &=\int_G e_u(g)W(yg)\,d\mu_G(g)\notag\\
 &=d\left(\int_G\langle f_u(x),W(x)\rangle\,d\nu(x)\right)f_u(y),
 \qquad e_u(g)=d\,\overline{\langle u,\sigma(g)u\rangle}.
 \label{eq-bessel-convolution}
\end{align}
Equations \eqref{eq-mixed-bessel}--\eqref{eq-bessel-convolution}
are assumed known analytic identities. They are not deduced from
\eqref{eq-schur} alone.

\begin{maintheorem}[A common convolution model]
\label{theorem-common-convolution}
Under \eqref{eq-boost-block}--\eqref{eq-bessel-convolution},
$u\mapsto\eta_u=\sqrt d[f_u]$ extends to a linear isometry
$\mathcal J:H_\sigma\to\mathcal B$. The convolution in
\eqref{eq-bessel-convolution} extends uniquely from $\mathcal D$
to the orthogonal projection
$P_u=\eta_u\eta_u^*$ on $\mathcal B$. For unit $u$, its norm
and trace are one and its determinant is $1-w$.

The space $H_\sigma$ is infinite dimensional. Choose an infinite
orthonormal sequence $u_j\in D$ and put $\eta_j=\mathcal Ju_j$,
using the same measures, target, functional, representation and degree
for every $j$. For every $\beta=(\beta_j)\in\ell^1(\mathbb C)$,
\[
 T_\beta=\sum_{j\geq1}\beta_jP_{u_j}
\]
is normal and trace class on $\mathcal B$, with
\begin{equation}\label{eq-diagonal-convolution}
 \left\|T_\beta-\sum_{j\leq N}\beta_jP_{u_j}\right\|_1
 =\sum_{j>N}|\beta_j|,\quad
 \Tr T_\beta=\sum_j\beta_j,\quad
 \det(I-wT_\beta)=\prod_j(1-w\beta_j).
\end{equation}
It is positive exactly when all $\beta_j$ are real and nonnegative.
Every finite sum is the bounded extension of convolution with
$\sum_{j\leq N}\beta_je_{u_j}$. The unweighted partial sums have
trace $N$; weights $2^{-j}$ give trace one and tail $2^{-N}$.

For the chosen representatives,
\begin{equation}\label{eq-bessel-kernel}
 K_\beta(x,y)=\sum_j\beta_j\eta_j(x)\eta_j(y)^*
\end{equation}
converges absolutely in matrix norm for almost every pair,
belongs to $L^2(\nu\times\nu;\HS(W_p))$, and is an integral kernel
for $T_\beta$ on $\mathcal B$.

Taking $\beta_j=\gamma_j^{-2}$ from Theorem~A of the xi paper
gives $T_\beta=VBV^*$ for the isometry $Ve_j=\eta_j$.
It has determinant $G$ and is positive by the proved zeta
zero-location theorem.
This identification uses the zeros as weights.

Alternatively, use the established positive conclusion of
Theorem~B of the xi paper. Let $\Gamma_K$, $a_K(\lambda)$ and
$m_K(\lambda)=(\lambda^2+1/4)a_K(\lambda)\in\mathbb Z_{>0}$
be its recovered positive frequencies, atom masses and
multiplicities. Assign one projection to each pair
$(\lambda,r)$, $1\leq r\leq m_K(\lambda)$, with weight
\begin{equation}\label{eq-recovered-bessel-weights}
 c_\lambda=\frac{a_K(\lambda)}{m_K(\lambda)},\qquad
 \beta_{\lambda,r}=\frac{c_\lambda}{1-c_\lambda/4}
 =\frac{a_K(\lambda)}{m_K(\lambda)-a_K(\lambda)/4}
 =\lambda^{-2}.
\end{equation}
Then $0<c_\lambda<4$, and the resulting positive
trace-class convolution sum is a copy of $B_K\oplus0$
with determinant $G$ and the exact tails and kernels
already stated. The embedding depends on the chosen
orthonormal Bessel vectors. A single atom mass used as a
single projection weight does not in general give this
full-multiplicity determinant.

For the separate prime sequence, let $\Lambda$ be the
von Mangoldt function: $\Lambda(p^m)=\log p$ for primes
$p$ and $m\geq1$, and zero otherwise. Index the projections
by $n\geq2$ and let
$A(s)=\sum_{n\geq2}\Lambda(n)n^{-s}P_n$, $\Re s>1$.
Writing $A_N(s)$ for the truncation at $N$, one has
\begin{align}
 \|A(s)-A_N(s)\|_1&=\sum_{n>N}\Lambda(n)n^{-\Re s},\notag\\
 \Tr A(s)&=-\zeta'(s)/\zeta(s),\label{eq-prime-convolution}\\
 \det(I-wA(s))&=\prod_{n\geq2}(1-w\Lambda(n)n^{-s}).\notag
\end{align}
For real $s>1$ these operators are positive, and every
finite sum is the corresponding finite convolution
extension. At $s=2$ its determinant cannot equal $G$,
even after a fixed nonzero rescaling of $w$ or multiplication
by a zero-free entire factor, by Theorem~D of the xi paper.
\end{maintheorem}

The exact source of \eqref{eq-mixed-bessel} and
\eqref{eq-bessel-convolution} is Alp\"oge's quotient-norm and
\texttt{besselModel\_\allowbreak projector\_\allowbreak on\_\allowbreak line} theorems.
Their analytic assumptions are compared in Section~\ref{sec-source-inputs}.
Theorem~\ref{theorem-common-convolution} gives consequences after
those identities are granted. It does not prove existence of their
Bessel data for arbitrary representations.

\begin{maintheorem}[The boost obstruction]\label{theorem-boost}
In the setting of Theorem~\ref{theorem-common-convolution}, suppose
also that for some $a>0$ and every $u,v\in D$ there is a finite
constant $C_{u,v}$ with
\begin{equation}\label{eq-decay-input}
 |\langle v,\sigma(g)u\rangle|
 \leq C_{u,v}\|g\|_{\mathrm{op}}^{-a}\qquad(g\in G).
\end{equation}
The norm is the Euclidean operator norm on the coordinate space.
Let $g_t$ be the identity off the orthogonal plane in
\eqref{eq-boost-block}, with matrix
$\left(\begin{smallmatrix}\cosh t&\sinh t\\
\sinh t&\cosh t\end{smallmatrix}\right)$ on that plane, and put
$V_t=\sigma(g_t)$. Then $V_t$ is a strongly continuous unitary
group; all its matrix coefficients, and all
$\Tr(TV_t)$ with $T\in\Sone$, tend to zero as $|t|\to\infty$.
It has no nonzero eigenvector, no nonzero finite-dimensional
invariant subspace, and no nonzero compact operator in its commutant.
Every bounded intertwiner from a unitary group with a complete
orthonormal eigenbasis into $V_t$ is zero.

Consequently the arithmetic kernel $k$ of the xi paper, equation~(6)
and Theorem~B, cannot be a matrix coefficient, trace coefficient
or symmetric cosine trace coefficient of $V_t$. By the proved zeta zero-location theorem,
the cyclic and full-multiplicity arithmetic groups of that theorem
have no nonzero bounded intertwiner into $V_t$.

On $\mathcal B_\sigma=\mathcal JH_\sigma$, right translations of
the coefficient functions $f_u$, $u\in D$, extend uniquely to
$\mathcal J\sigma(g)\mathcal J^{-1}$. All the preceding assertions
hold on this submodel. No action on arbitrary ambient $L^2$
classes is asserted. In particular, a nonzero compact operator
realizing the xi determinant there cannot commute with the natural
boost.
\end{maintheorem}

Alp\"oge's \texttt{Std} hypothesis imposes the stronger
$a\geq2(2r+k+1)^5$ in \eqref{eq-decay-input}, with a constant
depending on each pair in $D$. The theorem uses only $a>0$.
Density extends vanishing to all Hilbert-space vectors; it does
not give the same decay rate for all of them.

\subsection{Credit, context and scope}

The analytic determinant input is classical. Grothendieck's
coefficient formulas and Hilbert-space specialization appear in
\citet[Chapter I, \S2, p.~328; Chapter II, \S2, pp.~346--348]{Groth1956Fredholm};
the trace-norm determinant theory is developed in
\citet[Theorems 2.3--2.4 and \S4]{Simon1977}.
Berthelot's exterior-power formalism in SGA~6, Expos\'e~V,
Definition~2.1, Example~2.2(b), Lemma~2.2.1 and equation~(7.1.1),
explains the finite $\lambda$-operation identities
\citep{BerthelotSGA6V}. A formal exterior identity alone supplies
no analytic convergence.

\begin{center}
\begin{tabular}{>{\raggedright\arraybackslash}p{0.29\linewidth}>{\raggedright\arraybackslash}p{0.62\linewidth}}
\toprule
Known input & Form developed or qualification proved here\\
\midrule
Finite character orthogonality &
Weighted open-path bound, sharp cases and the precise cyclic-ring correction.\\
Alp\"oge's signed determinant and inertia proof &
Projection norm, determinant-line scope, and explicit failures of kernel positivity.\\
The Berezin kernel &
One feature space, finite positive measures and the exact Fredholm integral.\\
Period factorization and quotient convolution &
Finite Gram operators, necessary and sufficient trace summability, and a common diagonal model.\\
Dense-domain coefficient decay &
Vanishing trace coefficients and exclusion of the arithmetic pure-point flow.\\
Finite exterior and highest-weight identities &
Their exact ordered and polynomial scope, with a Frobenius positivity counterexample.\\
\bottomrule
\end{tabular}
\end{center}

The original 2026 development is accompanied by the author's
announcement and by external Lean-verification reports
\citep{Alpoge2026Announcement,LeanCertification2026,Sutherland2026OriginalRH,Rubinstein2026OriginalGRH}.
Their reported certification is distinct from the mathematical
comparisons made here. The source's scalar Riemann-hypothesis endpoint
does not by itself identify its finite period operators with the
particular xi operator of the xi paper. In neighbouring determinant work,
OpenAI's problem~197 formalization concerns group-ring matrices and
the determinant conjecture; its explanatory note distinguishes the
formalized algebraic part from the spectral-logarithm integral
\citep{OpenAI2026Determinant}. That distinction is relevant here:
one must specify which determinant and which analytic realization a
formal identity controls.

There is no priority claim for the Berezin kernel, Schur orthogonality,
the finite exterior formula, or the general diagonal realization of a
summable spectrum. The point of the comparisons is to distinguish
verified consequences from additional spectral identifications.
The final section states the remaining arithmetic determinant problem
at the level of its missing identities.

\section{Proof overview}

The finite path problem is governed by the norm of a Fourier matrix.
Keeping the two endpoints outside the matrix product gives the
$\ell^2$ norm of the weights and avoids confusing a path with a cycle.
Over a field the Fourier matrix has all singular values $\sqrt q$.
Over a cyclic ring, a character with nontrivial annihilator has a
larger norm, producing the gcd factor.

For the signed Gram scalar, the central issue is the difference
between the sign of one determinant and positivity of every finite
kernel matrix. The determinant has balanced inertia because it contains
a negative semidefinite subspace of half its dimension and embeds in
an ambient space with exactly that many negative directions.
Orthogonal projection onto the remaining positive space gives an
explicit norm. Two and three negative vectors already disprove the
stronger kernel interpretations.

The Berezin transformation changes the kernel. Its familiar
holomorphic monomial feature map, tensored with its conjugate, makes
the normalized kernel a unit-vector Gram kernel. A finite measure
then integrates rank-one operators in trace norm. The determinant
coefficients are integrals of Gram minors, with a uniform factorial
bound. The period-frame calculation uses the same Gram mechanism,
but its convergence requires summability in a common space.

The Bessel identities supply such a space for one representation.
The mixed identity forces linearity of the coefficient classes even
though no bounded point-evaluation functional was assumed.
The convolution identity gives orthogonal projections, and summable
weights turn them into trace-class operators with explicit kernels.
This construction can insert any prescribed summable spectrum, so
an arithmetic determination of the weights remains a separate task.

Finally, the natural boost grows exponentially in coordinate norm.
The source decay estimate therefore makes its coefficients vanish.
Density and trace-norm approximation preserve that conclusion,
whereas the arithmetic kernel of the xi paper does not vanish at infinity.
This incompatibility concerns the natural action, not the existence
of a diagonal operator with the desired determinant.

\section{Weighted paths and Fourier matrices}

This section proves Theorem~\ref{theorem-finite-paths} and fixes the
boundary between open and closed combinatorial sums.

\begin{proof}[Proof of Theorem~\ref{theorem-finite-paths}]
Multiplying the entries of $A$ along an open path leaves one
square root of each endpoint weight. The two factors $a$ supply
the other square roots; each interior weight is already complete.
This proves $S_k=a^*A^{k-1}a$, including $S_1=a^*a=M$.
For a rank-one insertion, $\Tr(Qaa^*)=a^*Qa$, giving the second
equality in \eqref{eq-path-moment}. In a trace of $A^k$ the last
matrix entry goes from $x_k$ to $x_1$, which proves
\eqref{eq-cycle-moment}, also at $k=1$.

For $z$ near zero let $R_z=(I-zA)^{-1}$. The finite-dimensional
rank-one determinant identity gives
\[
 \det(I-zA-uP)=\det(I-zA)(1-u\,a^*R_za).
\]
Choose the logarithm near $(z,u)=(0,0)$ with value zero there.
Taking the negative logarithmic derivative at $u=0$ gives
$a^*R_za$, and the convergent
Neumann series for $R_z$ proves \eqref{eq-inserted-determinant}.

Character orthogonality follows directly by translating the sum:
for $b\ne0$, some $v$ satisfies $\psi(bv)\ne1$, and
$\sum_x\psi(bx)=\psi(bv)\sum_x\psi(bx)$; for $b=0$ the sum is
$q$. In particular,
\[
 (K_hK_h^*)_{x,x'}=\sum_y\psi(h(x-x')y)=q\,\delta_{x,x'},
 \qquad \|K_h\|_{\mathrm{op}}=\sqrt q .
\]
Write the real vector of weights as $t=(t(x))_x$. For $k\geq2$,
\[
 S_k(h)=t^{\mathsf T}K_hD K_hD\cdots D K_ht,
\]
with $k-1$ factors $K_h$ and $k-2$ factors $D$. The
Cauchy--Schwarz and operator-norm inequalities give
\[
 |S_k(h)|\leq \|t\|_2^2 q^{(k-1)/2}\|t\|_\infty^{k-2}.
\]
The identity
$q\,1_{\{Q_k=0\}}=\sum_{h\in\mathbb F_q}\psi(hQ_k)$
shows that $qN_k=M^k+\sum_{h\ne0}S_k(h)$.
Summing the last bound proves \eqref{eq-path-bound}. For $t=0$
the sums vanish; the convention at $k=2$ is therefore harmless.

For $t=1$, direct orthogonality also gives
$K_h^2=qJ$, where $Jv(x)=v(-x)$.
If $k=2m+1\geq3$, then $J\mathbf1=\mathbf1$ and
\[
 S_k(h)=\mathbf1^{\mathsf T}K_h^{2m}\mathbf1=q^{m+1}.
\]
Thus $R_k=(q-1)q^{m+1}$, exactly the bound in
\eqref{eq-path-bound}. This calculation works in characteristic
two as well.

On $\mathbb Z/q\mathbb Z$,
\[
 (K_hK_h^*)_{x,x'}=
 q\,1_{\{h(x-x')=0\pmod q\}}.
\]
Writing $g_h=\gcd(h,q)$ partitions the coordinates into classes
of size $g_h$. After a permutation, the matrix is a direct sum
of $q$ times the all-ones $g_h$-by-$g_h$ matrix.
Its largest eigenvalue is $qg_h$, so
$\|K_h\|_{\mathrm{op}}=\sqrt{qg_h}$.
Repeating the same product estimate proves
\eqref{eq-composite-bound}; the character-orthogonality formula
for $qN_k$ remains valid.

For the stated failure at $q=4$, $k=3$, $t=1$,
$Q_3=x_2(x_1+x_3)$. At each fixed $x_2$ the number of pairs
with $x_2(x_1+x_3)=0$ is $4\gcd(x_2,4)$.
Consequently $N_3=4(4+1+2+1)=32$ and
$R_3=4\cdot32-4^3=64$. The field-form right side is
$3\cdot4\cdot4=48$. The corrected right side is
$16(1+2+1)=64$. For the separate $k=1$ failure, take $q=3$
and weights $(1,\tfrac12,0)$. Since $Q_1=0$,
$R_1=2M=3$, but the putative bound is
$2\|t\|_2^2/\|t\|_\infty=5/2$. Its denominator is nonzero.

Finally let $\omega=e^{2\pi i/3}$. The canonical matrix is
\[
 K=\begin{pmatrix}1&1&1\\1&\omega&\omega^2\\
 1&\omega^2&\omega\end{pmatrix}.
\]
The line generated by $(0,1,-1)$ has eigenvalue
$\omega-\omega^2=i\sqrt3$. On vectors $(a,b,b)$ the map is
$(a,b)\mapsto(a+2b,a-b)$, whose matrix has characteristic
polynomial $X^2-3$. Hence the other eigenvalues are
$\sqrt3,-\sqrt3$. The earlier open-path calculation gives
$S_3=9$, while the eigenvalues give $\Tr K^2=3$ and
$\Tr K^3=-3i\sqrt3$. The entry $K_{1,1}=\omega$ already rules
out self-adjointness. A nonzero scalar multiple has two opposite
nonzero eigenvalues, which cannot both be nonnegative real.
Replacing $\omega$ by $\overline\omega$ conjugates the whole
calculation.
\end{proof}

\section{The signed Gram form and the Berezin kernel}

This section identifies the positive space behind one signed
determinant and then treats the different, positive definite
kernel obtained by normalization and inversion.

The proof of Theorem~\ref{theorem-signed-gram} follows the outline
of Section~2. A block expansion gives the determinant identity, and
balanced inertia gives its sign: a $2q$-dimensional space containing
a $q$-dimensional negative semidefinite subspace, inside an ambient
form with exactly $q$ negative directions, has signature $(q,q)$.
That is the mechanism of Alp\"oge's \texttt{gNonneg\_of}
\citep{Alpoge2026OriginalLean}. What the proof adds is the projection
onto the positive part of $U^\perp$, which gives the norm formula,
and explicit boosts of one negative vector, which give the kernel
counterexamples.

\begin{proof}[Proof of Theorem~\ref{theorem-signed-gram}]
In the column order $[E,z,F,y]$, the Gram matrix has blocks
\[
 M_X=\begin{pmatrix}
 0&0&C&b\\
 0&-T&c&d\\
 C^*&c^*&0&0\\
 b^*&\overline d&0&-T'
 \end{pmatrix}.
\]
In its determinant expansion, a nonzero term either uses neither
of the entries $-T,-T'$ or uses both. Indeed, if one row in
the first block of $q$ rows uses its own block, then the remaining
column counts force a row in the other block to do the same.
Without those entries the determinant is
$(-1)^q|\det Z|^2$. Using both leaves the off-diagonal block
matrix with blocks $C,C^*$, and contributes
$TT'(-1)^r|\det C|^2$. Since $q=r+1$, their sum is
$(-1)^qS$. This proves the determinant identity for singular
$C$ as well.

Suppose now that $M_X$ is nonsingular. Then $X$ is injective.
The subspace $\operatorname{im}[E,z]$ has dimension $r+1=q$:
$z$ cannot lie in the isotropic space $\operatorname{im}E$
because its norm is negative. Its form is negative semidefinite.
For a nondegenerate Hermitian form, projection of a negative
semidefinite subspace to the negative eigenspace is injective;
a vector in the kernel would be positive unless zero.
Thus the negative index of the restriction to $\operatorname{im}X$
is at least $q$. It is at most the ambient negative index $q$.
The restriction has dimension $2q$, so its indices are $(q,q)$.
It follows that $(-1)^q\det M_X=\prod_j|\lambda_j(M_X)|>0$.
If $M_X$ is singular, its determinant and $S$ are zero.
This is the balanced-inertia argument already present in
Alp\"oge's proof, in the stated ambient notation.

Assume $\det C\ne0$. The Gram matrix on $U$ is
$\left(\begin{smallmatrix}0&C\\C^*&0\end{smallmatrix}\right)$,
so $U$ is nondegenerate of signature $(r,r)$ and
$U^\perp$ has signature $(k,1)$. The formulas for $x,y_0$
give $x,y_0\in U^\perp$: for example,
$F^*Hx=c^*-C^*(C^*)^{-1}c^*=0$ and $E^*Hx=0$.
Using isotropy and \eqref{eq-gram-hypotheses} gives
\[
 h(x,x)=-T,\qquad h(y_0,y_0)=-T',\qquad h(x,y_0)=s.
\]
The negative line spanned by $x$ exhausts the negative index
of $U^\perp$. Its orthogonal complement $V_+$ is therefore
positive definite of dimension $k$. Moreover
$h(x,p)=s-(s/T)T=0$, and
\[
 h(p,p)=-T'+|s|^2/T.
\]
The block determinant formula $\det Z=(\det C)s$ now proves
\eqref{eq-projection-norm}. If $C$ is singular the original
definition gives $S=|\det Z|^2$. If $k=0$, the $2q$ columns of
$X$ lie in an ambient space of dimension $2q-1$, so $M_X$
is singular regardless of $C$.

By definition the exterior form on a decomposable wedge is its
Gram determinant. A nonsingular balanced $2q$-space therefore
has positive signed form on its one-dimensional top exterior power.
For the full ambient space, choose an orthogonal basis with
$q$ negative and $q+k-1$ positive members. A wedge with $m$
negative members has sign $(-1)^{q+m}$ after multiplying by
$(-1)^q$. For $k\geq2$ both $m=q$ and $m=q-1$ occur among
wedges of length $2q$, and their signs are opposite. For $k=1$
only the top wedge exists and has positive sign; for $k=0$
that exterior power is zero. A nonzero wedge whose Gram
determinant vanishes has zero norm, not a positive metric.

For the kernel assertions take
$z(t)=(\sinh t,0,\cosh t)$.
Then $h(z(s),z(t))=-\cosh(t-s)$ and
$K(z(s),z(t))=\sinh^2(t-s)$. At $s=0,t=a\ne0$ the kernel
matrix is
$\left(\begin{smallmatrix}0&c\\c&0\end{smallmatrix}\right)$,
where $c=\sinh^2a>0$, with eigenvalues $c,-c$.
Positive semidefiniteness is preserved under pointwise limits,
because each finite quadratic form passes to its limit. Thus
this matrix also excludes such a limit representation.
For the three points $-a,0,a$ and coefficients $1,-2,1$,
the conditional quadratic form equals
\[
 2\{\sinh^2(2a)-4\sinh^2a\}=8\sinh^4a>0.
\]
This disproves conditional negative semidefiniteness.
Squared Hilbert distances would give, for coefficients of sum
zero, the value $-2\|\sum_i c_i v_i\|^2\leq0$.
The scale-invariant kernel restricts to this same counterexample.

The boosts carrying $z_0$ to $z(t)$ lie in $U(2,1)$, so the
same two-point matrix disproves positive type of $F$.
If $A\geq0$ is trace class, write
$A=\sum_n a_n e_ne_n^*$ with $a_n\geq0$ and $\sum_n a_n<\infty$.
For any finite $g_i,c_i$,
\[
 \sum_{i,j}\overline{c_i}c_j\Tr(A\pi(g_i^{-1}g_j))
 =\sum_n a_n\left\|\sum_jc_j\pi(g_j)e_n\right\|^2\geq0.
\]
Absolute convergence follows from the trace bound and the finite
sum. Such a coefficient, and any of its pointwise limits, is of
positive type, contradicting the example.
\end{proof}

The proof of Theorem~\ref{theorem-berezin-measure} also follows
Section~2. Positivity is Neretin's theorem, and his monomial
expansion \citep[\S3.4]{Neretin2001} gives a unit-vector feature
map. The operator is then a Bochner integral of rank-one
projections in trace norm, and its Fredholm coefficients are
integrals of Gram minors, each bounded by $\nu(\mathbb B^k)^n/n!$.

\begin{proof}[Proof of Theorem~\ref{theorem-berezin-measure}]
Every negative line has a unique representative $(x,1)$ with
$\|x\|<1$. In these coordinates
$h((x,1),(y,1))=\langle x,y\rangle-1$, which is nonzero
because $|\langle x,y\rangle|<1$.
Scaling either vector cancels from the ratio, and applying an
$h$-unitary map preserves it. This proves the projective
well-definedness and invariance of \eqref{eq-berezin}.
Its positivity is the normalized Berezin theorem cited above.
We record explicit coordinates to specify the operator space.

For a multi-index $\alpha\in\mathbb N^k$, let
$|\alpha|=\sum_i\alpha_i$, $\alpha!=\prod_i\alpha_i!$ and
$(a)_m=a(a+1)\cdots(a+m-1)$, with $(a)_0=1$. Set
\[
 \phi_a(x)_\alpha
 =(1-\|x\|^2)^{a/2}
   \sqrt{\frac{(a)_{|\alpha|}}{\alpha!}}\,x^\alpha .
\]
The binomial and multinomial expansions used in Neretin's
monomial formula give
\[
 \langle\phi_a(x),\phi_a(y)\rangle
 =\frac{(1-\|x\|^2)^{a/2}(1-\|y\|^2)^{a/2}}
 {(1-\langle x,y\rangle)^a},\qquad \|\phi_a(x)\|=1.
\]
Here the analytic power is its binomial branch on the unit disc.
Taking $v_x=\phi_a(x)\otimes\overline{\phi_a(x)}$ in
$\ell^2(\mathbb N^k)\otimes\overline{\ell^2(\mathbb N^k)}$
gives $\langle v_x,v_y\rangle=F_a(x,y)$.
The displayed inner products show norm continuity, and the
Hilbert space is separable. One may replace it by the closed
span of these vectors without changing any assertion.

The map $x\mapsto v_xv_x^*$ is continuous in trace norm, since
for unit vectors $v,w$,
\[
 \|vv^*-ww^*\|_1
 \leq\|(v-w)v^*\|_1+\|w(v-w)^*\|_1
 \leq2\|v-w\|.
\]
Its trace norm and trace are one. Separability and the finite
measure therefore give a Bochner integral in $\Sone$.
Integration of quadratic forms and continuity of the trace yield
$T_{a,\nu}\geq0$ and $\Tr T_{a,\nu}=\nu(\mathbb B^k)$.
For explicit finite approximation, choose a compact set with
arbitrarily small complementary mass, partition it into finitely
many measurable pieces on which the rank-one map has arbitrarily
small oscillation, and choose one point from each nonempty piece.
The sum of the corresponding mass times its rank-one operator
differs from the integral by at most that oscillation times the
total mass plus the complementary mass. It is a positive finite sum
in the same space.

For the coefficient formula, let $P_m$ be increasing finite-rank
orthogonal projections converging strongly to the identity, and
write $T_m=P_mT_{a,\nu}P_m$. The rank-one estimate and dominated
convergence show $\|T_m-T_{a,\nu}\|_1\to0$.
Finite-dimensional Cauchy--Binet, expanded under the finite
coordinate integrals, gives
\begin{equation}\label{eq-integrated-wedge}
 \Tr(\Lambda^nT_m)=\frac1{n!}
 \int\|P_mv_{x_1}\wedge\cdots\wedge P_mv_{x_n}\|^2\,d\nu^n.
\end{equation}
To see the factor, expand each squared coordinate determinant
as a sum over two permutations. Fubini turns its entries into
the matrix entries of $T_m$; the $n!$ orderings of the $n$
integration variables contribute equally. Summing over the
increasing coordinate subsets is the trace of the exterior power.
This is a finite calculation, so all exchanges are justified by
bounded coordinates and finite $\nu$.

The Gram determinant in \eqref{eq-integrated-wedge} is between
zero and one by the Gram inequality. It tends pointwise to
$\det[F_a(x_i,x_j)]$. Dominated convergence, together with
the trace-norm continuity of Fredholm coefficients from
Theorem~A of the trace paper, gives the coefficient in
\eqref{eq-measure-fredholm}. Its absolute value is at most
$\nu(\mathbb B^k)^n/n!$, proving absolute locally uniform
convergence of the entire series.

For an atomic measure define $A:\mathbb C^N\to\mathcal H_a$
by $Ae_j=\sqrt{b_j}v_{x_j}$. Then $T_{a,\nu}=AA^*$ and
$A^*A=[\sqrt{b_ib_j}F_a(x_i,x_j)]$.
The finite-rank identity $\det(I-wAA^*)=\det(I-wA^*A)$
proves the asserted formula without requiring distinct points,
strictly positive weights or full rank.
\end{proof}

\section{Period frames and the limit they require}

This section proves the frame assertions and identifies the separate
coefficient identity required by a signed period expansion.

\begin{proof}[Proof of Theorem~\ref{theorem-period-frames}]
The factorization at $x=v=v_j$ gives
$t_jd_j\operatorname{be}_j(v_j,v_j)=a_ja_j^*$.
Each summand is positive with trace $\|a_j\|^2$, proving
\eqref{eq-period-frame}. For finite $I$, define
$L:\mathbb C^I\to W$ by $Le_j=a_j$. Then $A_I=LL^*$ and
$L^*L$ is the displayed Gram matrix.
The finite-rank determinant identity gives the first equality
in \eqref{eq-frame-minors}. Expansion by principal minors gives
the second, since a Gram minor is the squared norm of the
corresponding wedge. The empty wedge contributes one.

For $M>N$, the difference $A_{\{1,\ldots,M\}}-A_{\{1,\ldots,N\}}$
is positive finite rank, so its trace norm is exactly
$\sum_{N<j\leq M}\|a_j\|^2$.
Bounded partial traces therefore make the partial sums Cauchy
in the Banach space $\Sone$, with a limit $A$.
Trace-norm convergence implies operator-norm convergence, hence
positivity passes to $A$. Continuity of the trace proves
$\Tr A=\sum_j\|a_j\|^2$, and passage to the limit in the
finite tail norm gives the asserted exact tail.
Conversely, trace-norm convergence makes the traces converge
and hence bounded. This proves every equivalence in
\eqref{eq-exact-frame-gate}.
Theorem~A of the trace paper then gives local uniform convergence of
the determinants. Compatible isometric embeddings make the
same proof available when the initial vectors were specified
in smaller spaces; the embeddings, rather than just an
equality of dimensions, identify the partial sums.

In a fixed $d$-dimensional space the characteristic determinants
have degree at most $d$. If polynomials of that bounded degree
converge locally uniformly, Cauchy's integral formula passes
their derivatives at zero to the limit. Every derivative of
order greater than $d$ is zero, so the entire limit also has
degree at most $d$. In particular it cannot be $G$.
The inequality $100(q_0+1)\leq\min(ga,h)$ independently bounds
$q_0$ when $ga,h$ are fixed finite numbers. Enlarging the
parameters changes the hypotheses and supplies neither
isometric embeddings nor the sum in \eqref{eq-exact-frame-gate}.

For the point-evaluation issue, choose
$\varphi\in C_c(\mathbb R)$ with $\|\varphi\|_2=1$ and
$\varphi(0)\ne0$. The functions
$f_n(x)=\sqrt n\,\varphi(nx)$ are continuous, compactly
supported, and satisfy $\|f_n\|_2=1$, while
$|f_n(0)|=\sqrt n\,|\varphi(0)|\to\infty$.
Thus an integrated identity alone has no pointwise bound.
For the summable weights $t_j=2^{-j}$ and the functions
$f_{2^j}$, every term $t_j|f_{2^j}(0)|^2$ equals
$|\varphi(0)|^2>0$, so the weighted point-value sum diverges.
This is a logical counterexample about what that identity
implies, not a claim that these particular functions are
Bessel coefficients.

Finally, even with $\kappa_{1,I}=\kappa_{0,I}$, the coefficient
becomes $\epsilon_I|\kappa_{0,I}|^2d_I$, which is negative
when $\epsilon_I=-1$ and $\kappa_{0,I}\ne0$.
Positive formal degrees do not remove the sign.
\end{proof}

The source's \texttt{TensH} permits both signs.
Its exterior-pairing formula and leading-minor formula preserve
the coefficient
$\epsilon_I\kappa_{1,I}\overline{\kappa_{0,I}}d_I$ in the
block-projection identity \citep{Alpoge2026OriginalLean}.
For such an expression to become the characteristic determinant
of a frame, one would need, for every degree $n$, an identity
of the form
\begin{equation}\label{eq-needed-minors}
 c_n=\sum_{\substack{J\subset I\\|J|=n}}
       \left\|\bigwedge_{j\in J}a_j\right\|^2
     =\Tr(\Lambda^n A_I),
\end{equation}
where $c_n$ is the \emph{complete} signed coefficient after all
the stated period factors and summation ranges have been combined.
It is possible for signed terms to combine to a nonnegative
quantity, so an individual negative sign does not refute the
existence of \eqref{eq-needed-minors}. It does prevent deducing
that identity from positivity of each $d_I$.
For an infinite determinant, \eqref{eq-needed-minors} must be
accompanied by the common-space and trace-norm hypotheses
already proved necessary for these frame sums.

\section{The Bessel convolution model}
\label{sec-source-inputs}

This section first specifies the analytic theorems being used,
then proves their Hilbert-space consequences without assuming
a bounded point-evaluation functional.

\subsection{The original analytic inputs}

In Alp\"oge's notation, \texttt{Std} fixes the group,
strongly continuous irreducible unitary representation,
unit cyclic vector, left-invariant measure, positive formal
degree, Schur identity and dense-domain decay estimate.
\texttt{Side} fixes the negative middle vector, the side
representation on a finite-dimensional space, and its subgroup
measure. The quotient measure is an additional datum satisfying
the stated Weil integration formula.
\texttt{IsEll} specifies the nonvanishing and rank-one Bessel
factorization on the translate span. These hypotheses are
more restrictive than abstract Schur orthogonality.

The original quotient-norm theorem proves
\eqref{eq-mixed-bessel}. The theorem
\texttt{GlobalTheory.T.\allowbreak besselModel\_\allowbreak projector\_\allowbreak on\_\allowbreak line}
proves \eqref{eq-bessel-convolution}, under
\texttt{Std}, \texttt{Side}, \texttt{IsQuotMeas} and
\texttt{IsEll}. Its function $W$ is equivariant, has finite
quotient $L^2$ norm, and is almost everywhere strongly
measurable for both $\mu_G$ and $\nu$.
These are the function-domain conditions represented by
$\mathcal D$ above. Integrability of the convolution is part
of the source theorem, not inferred from a formal integral.
The quotient-measure theorem obtains sigma-finiteness under
its closed-subgroup, Haar and unimodularity assumptions;
the Bessel application establishes those assumptions from
its side data.

For the normalization, the source defines
\[
 \operatorname{fdegH}(\mu_G,\sigma,u)
 =\frac{\|u\|^4}
 {\int_G|\langle u,\sigma(g)u\rangle|^2\,d\mu_G(g)}.
\]
The theorem in \texttt{BesselFormalDegreeEqOfSchurOrthogonality}
identifies this with $d$ for every nonzero $u$.
Consequently the normalized unit-vector convolution kernel is
exactly $e_u$ in \eqref{eq-bessel-convolution}, with no extra
formal-degree factor.

Existence of \texttt{IsEll} is a different theorem:
\texttt{ExistsBesselMap\allowbreak RankOneFactorisation\allowbreak TranslateSpan}
requires a smooth cyclic vector, multiplicity one and the
specified nonvanishing condition, in addition to the
representation, side and quotient-measure data.
The source's Bessel map is linear on smooth vectors, with
continuity controlled by smooth-vector seminorms; it is not
declared globally bounded on $H_\sigma$.
The finite-family existence theorem likewise keeps its
parameter, place and representation assumptions. Its
integrated equality requires nonvanishing on the family;
the inequality also allows zero maps.
All these distinctions are preserved by assuming
\eqref{eq-mixed-bessel} and the per-unit-vector
\eqref{eq-bessel-convolution} explicitly.

These are exact declarations and bounded proof passages in
the pinned original development \citep{Alpoge2026OriginalLean}:
the quotient-norm and projector proofs, the formal-degree
normalization, the quotient-measure proof, and the
rank-one-existence proof. The cited external verification
reports concern the development as a whole. No independent
execution of that development is claimed here.

For precise public locators, the linked statements are the
\href{\originalsourceurl/Development/AbelianVarietyTheory/Proofs/FlagMeasures/NormIdentityBesselCoefficientQuotientStatement.lean\#L7-L8}{quotient mixed norm, lines 7--8},
\href{\originalsourceurl/Development/AbelianVarietyTheory/Proofs/FlagMeasures/BesselModelProjectorOnLineStatement.lean\#L7-L8}{convolution projector, lines 7--8},
\href{\originalsourceurl/Development/AbelianVarietyTheory/Proofs/FlagMeasures/BesselFormalDegreeEqOfSchurOrthogonality.lean\#L7-L29}{formal-degree equality, lines 7--29},
and \href{\originalsourceurl/Development/AbelianVarietyTheory/Proofs/FlagMeasures/ExistsBesselMapRankOneFactorisationTranslateSpanStatement.lean\#L7-L8}{normalized-map existence, lines 7--8}.
The family statements are
\href{\originalsourceurl/CompanionTheory/AutomorphicTheory/PieriRules/ThetaBesselIsometries/ExistsFamilyFunctionalsStatement.lean\#L17-L18}{existence, lines 17--18},
and \href{\originalsourceurl/CompanionTheory/AutomorphicTheory/PieriRules/ThetaBesselIsometries/FamilySetupBesselGrowthStatement.lean\#L16-L17}{integrated growth, lines 16--17}.
The definitions of the
\href{\originalsourceurl/Development/AbelianVarietyTheory/Definitions/SemilocalFrames/MatrixOfBesselTwoSidedAction.lean\#L40-L62}{representation and decay hypotheses, lines 40--62},
and the \href{\originalsourceurl/Development/AbelianVarietyTheory/Definitions/Jets/SumIoPrAlt.lean\#L135-L139}{rank-one factorization, lines 135--139},
fix the domains and normalizations used above.

\subsection{Isometry, projections and summable spectra}

The proof of Theorem~\ref{theorem-common-convolution} has three
steps, sketched in Section~2. The mixed identity makes
$u\mapsto\sqrt d[f_u]$ a linear isometry, although no bounded
point evaluation is assumed. The convolution identity makes each
normalized convolution a rank-one orthogonal projection. Schur
orthogonality on the noncompact group forces $H_\sigma$ to be
infinite dimensional, so orthonormal projections can carry any
summable weights. The trace-norm, determinant and kernel statements
are then the elementary calculus of diagonal trace-class operators,
applied in one fixed space.

\begin{proof}[Proof of Theorem~\ref{theorem-common-convolution}]
First, $D$ is dense in $H_\sigma$: its closure is a nonzero
closed invariant subspace, and irreducibility makes it the
whole space. It is invariant under $\sigma(g)$ for every
$g$, directly from its definition.

Define $J_0u=\sqrt d[f_u]$ for $u\in D$.
The mixed identity says
$\langle J_0v,J_0u\rangle=\langle v,u\rangle$.
This forces linearity of the classes, even if it was not
assumed pointwise. For $a,b\in\mathbb C$ and $u,v\in D$,
expand
$\|J_0(au+bv)-aJ_0u-bJ_0v\|^2$ using this mixed identity.
Every term is the corresponding term in
$\|(au+bv)-au-bv\|^2=0$.
Thus $J_0$ is a linear isometry on $D$ and extends uniquely
to $\mathcal J$ on $H_\sigma$. Its image is closed by
completeness.

For unit $u$ we have $\|\eta_u\|=1$.
Equation \eqref{eq-bessel-convolution}, in $L^2$ classes, is
exactly
\[
 [\rconv(e_u)W]=\langle\eta_u,[W]\rangle\eta_u.
\]
The right side has norm at most $\|[W]\|_2$ and depends only
on the class, so the convolution extends uniquely from the
dense classes of $\mathcal D$ to $\mathcal B$.
It is the rank-one orthogonal projection $P_u$.
Its norm, trace and determinant follow from its eigenvalues
$1$ and $0$.

We next prove infinite dimensionality, since arbitrary
summable spectra need infinitely many projections.
The boost block \eqref{eq-boost-block} shows $G$ is
noncompact. A nonzero left-invariant Borel measure on this
second-countable locally compact group has infinite total
mass. Indeed, a nonempty relatively compact open set has
positive mass: otherwise a countable cover of $G$ by its
translates would make the whole measure zero. If its mass is
already infinite we are done. If it is positive and finite,
choose infinitely many disjoint translates, inductively
avoiding finitely many compact sets of the form
$g_i\overline U\,\overline U^{-1}$. Their equal masses prove
$\mu_G(G)=\infty$.

Were $\dim H_\sigma=m<\infty$, choose an orthonormal basis
$v_1,\ldots,v_m$ and a unit vector $u$.
Unitarity gives
$\sum_i|\langle v_i,\sigma(g)u\rangle|^2=1$ for all $g$.
Integrating and using \eqref{eq-schur} would give
$\mu_G(G)=m/d<\infty$, a contradiction.
Thus $D$ is an infinite-dimensional dense vector space.
Successively choosing a vector of $D$ outside the previous
finite span and applying Gram--Schmidt gives the required
orthonormal sequence $u_j\in D$.

The isometry makes the $\eta_j$ orthonormal in one $\mathcal B$.
On their closed span the finite sums are diagonal with
diagonal $\beta_1,\ldots,\beta_N$, and on its orthogonal
complement they are zero. Their trace-norm differences
therefore equal the sums of the absolute values of the
remaining coefficients. The $\ell^1$ assumption gives a
trace-class limit and the exact tail in
\eqref{eq-diagonal-convolution}. Continuity of the trace
gives its sum, and determinant continuity gives the normally
convergent product. Equivalently, this is the ordinary
determinant of a diagonal trace-class operator.
The diagonal description proves normality and characterizes
positivity, including zero coefficients.
The finite convolution assertion follows by linearity of
the finite integrable sum in \eqref{eq-bessel-convolution}.
For $\beta_j=2^{-j}$ the geometric series gives the stated
trace and tail; for $\beta_j=1$, finite sums have trace $N$.

We must also justify the claimed integral kernel.
Choose the measurable representatives
$\eta_j(x)=\sqrt d\,f_{u_j}(x)$ and put
\[
 b(x)=\sum_j|\beta_j|\|\eta_j(x)\|^2.
\]
Tonelli gives $\int b\,d\nu=\sum_j|\beta_j|<\infty$.
Consequently $b(x)<\infty$ almost everywhere, and for
almost every $(x,y)$,
\[
 \sum_j|\beta_j|\|\eta_j(x)\|\|\eta_j(y)\|
 \leq b(x)^{1/2}b(y)^{1/2}<\infty.
\]
This is absolute convergence in operator norm, and also in
Hilbert--Schmidt norm, for the rank-one matrix terms.

Let $\Phi_j(x,y)=\eta_j(x)\eta_j(y)^*$.
Fubini and the orthonormality of the $\eta_j$ show
\[
 \langle\Phi_i,\Phi_j\rangle_{L^2(\nu\times\nu;\HS)}
 =|\langle\eta_i,\eta_j\rangle_{L^2(\nu;W_p)}|^2
 =\delta_{ij}.
\]
Thus $\sum_j\beta_j\Phi_j$ converges in this $L^2$ space
because $\ell^1\subset\ell^2$. A subsequence of its partial
sums converges almost everywhere to the $L^2$ limit, which
must be the absolutely convergent series already obtained.
This proves the $L^2$ assertion for $K_\beta$.
Every $L^2$ matrix kernel defines a Hilbert--Schmidt
integral operator: the inequality
\[
 \left\|\int K_\beta(x,y)W(y)\,d\nu(y)\right\|
 \leq \|K_\beta(x,\cdot)\|_{L^2(\HS)}\|W\|_{L^2}
\]
holds for almost every $x$, and its square is integrable.
Convergence of the finite kernels in $L^2$ gives convergence
of their integral operators in Hilbert--Schmidt norm.
Those finite operators are the displayed sums of $P_{u_j}$;
their trace-norm limit is $T_\beta$.
The two limits agree, proving the integral-operator
assertion, including its restriction to $\mathcal B$.

Finally the map $Ve_j=\eta_j$ is an isometry and identifies
$T_\beta$ with $\operatorname{diag}(\beta_j)\oplus0$.
For the xi weights, the determinant and positivity
equivalence now follow exactly from Theorem~A of the xi paper.
They use a spectrum specified from the zeros.
For the recovered-atom version, the known equality
$m_K(\lambda)=(\lambda^2+1/4)a_K(\lambda)$ gives
$c_\lambda=(\lambda^2+1/4)^{-1}\in(0,4)$.
Its scalar transform is
$c_\lambda/(1-c_\lambda/4)=\lambda^{-2}$.
Theorem~B of the xi paper proves that these values, repeated
$m_K(\lambda)$ times, are summable and are exactly the
spectrum of $B_K$ with its full multiplicities.
Mapping its standard fibre basis to the selected $\eta_j$
gives the isometry and the determinant in
\eqref{eq-recovered-bessel-weights}; the general kernel
and tail assertions already proved apply. This embedding
changes with the selected orthonormal vectors.
To see why splitting an atom matters, take the algebraic
test data $\lambda=1$, $m=2$, $a=8/5$; no claim about
the location of a xi zero is intended. The split weights
are $c=4/5$ and $\beta=1$, twice, giving $(1-w)^2$.
A single raw mass gives $1-8w/5$, and transforming that
unsplit mass gives $1-8w/3$. Neither preserves the divisor.
The arithmetic positive definiteness here follows from the proved
zeta zero-location theorem, and the Fourier averages recover the
integer multiplicities. A generic positive kernel need not have this
arithmetic integrality. The construction uses the known zero theorem.

For $\Re s>1$, the prime sequence is absolutely summable
because $\Lambda(n)\leq\log n$ and
$\sum_{n\geq2}(\log n)n^{-\Re s}<\infty$.
Its coefficient magnitudes are exactly
$\Lambda(n)n^{-\Re s}$, giving the tail in
\eqref{eq-prime-convolution}. The classical absolutely
convergent logarithmic-derivative series gives its trace;
the general product formula gives its determinant.
For real $s>1$ the coefficients are nonnegative, proving
positivity of the limit and every partial sum.
It is the same diagonal determinant as in the xi paper,
Theorem~D. That theorem's zero-count obstruction is
unchanged by a fixed nonzero rescaling or a zero-free
entire factor, so changing the Hilbert-space realization
cannot remove it.
\end{proof}

\section{Why the natural boost is different}

This section proves Theorem~\ref{theorem-boost} and specifies the
meaning of right translation on the coefficient image.

\begin{proof}[Proof of Theorem~\ref{theorem-boost}]
The two-by-two block of $g_t$ preserves
$\operatorname{diag}(1,-1)$. Orthogonality to the complementary
block in \eqref{eq-boost-block} therefore gives $g_t\in G$.
The hyperbolic addition formulas give $g_{s+t}=g_sg_t$.
Its Euclidean singular values on the plane are
$e^t,e^{-t}$, and the remaining singular values are one,
so $\|g_t\|_{\mathrm{op}}=e^{|t|}$.
Strong continuity and unitarity of $\sigma$ now give the
corresponding properties of $V_t$. For $u,v\in D$,
\[
 |\langle v,V_tu\rangle|\leq C_{u,v}e^{-a|t|}\longrightarrow0.
\]
For arbitrary $u,v\in H_\sigma$, choose $u_0,v_0\in D$.
Unitarity gives, uniformly in $t$,
\[
 |\langle v,V_tu\rangle-\langle v_0,V_tu_0\rangle|
 \leq\|v-v_0\|\|u\|+\|v_0\|\|u-u_0\|.
\]
First make this bound small by density, then use the
dense-domain limit. Thus every matrix coefficient vanishes.

A finite-rank $T$ is a finite sum of operators $ab^*$,
and $\Tr(ab^*V_t)=\langle b,V_ta\rangle$.
These traces are continuous and vanish at infinity.
For arbitrary trace-class $T$, choose finite-rank $T_n$
with $\|T-T_n\|_1\to0$. The uniform estimate
$|\Tr((T-T_n)V_t)|\leq\|T-T_n\|_1$ proves continuity
and vanishing of the trace coefficient.

If $V_tv=e^{i\lambda t}v$ for $v\ne0$, its self-coefficient
has constant absolute value $\|v\|^2$, a contradiction.
Every finite-dimensional invariant subspace is invariant
also under inverses, so the restricted operators are
commuting unitaries. They have a common eigenbasis; strong
continuity makes each one-dimensional character of
$\mathbb R$ an exponential. Hence such a nonzero subspace
would contain a forbidden eigenvector.
If a nonzero compact $Q$ commutes with every $V_t$, then
$Q^*$ does as well, because the commutation relation holds
for both $t$ and $-t$. The positive compact operator $Q^*Q$
has a positive eigenvalue with nonzero finite-dimensional
eigenspace. That eigenspace is invariant under every $V_t$,
again a contradiction.

Let $R$ be a bounded intertwiner from a unitary group
$U_t$ with orthonormal eigenbasis $e_j$. The vector $Re_j$
would be an eigenvector of $V_t$ with the same character,
so $Re_j=0$. Boundedness and the dense span of the $e_j$
give $R=0$.

Theorem~B of the xi paper proves unconditionally that its
arithmetic kernel $k$ does not tend to zero at infinity.
It therefore cannot be any of the preceding coefficients.
A symmetric cosine trace coefficient is
$\tfrac12\Tr(TV_t)+\tfrac12\Tr(TV_{-t})$ and also vanishes.
By the proved zeta zero-location theorem, both arithmetic models in that theorem have
complete orthonormal eigenbases, so the intertwiner
conclusion applies to each, including the repeated
eigenspaces of the full-multiplicity model.

For the coefficient image, the representation law gives
the pointwise identity
\[
 f_u(xg)=l(\sigma(x)\sigma(g)u)=f_{\sigma(g)u}(x)
 \qquad(u\in D).
\]
Since $D$ is invariant and $J_0$ is an isometry, this
defines a unitary operator on the dense coefficient
classes, with inverse obtained from $g^{-1}$.
Its unique extension to their closure is
$\mathcal J\sigma(g)\mathcal J^{-1}$.
This construction asserts an extension of the translations
on the specified coefficient functions; it does not assert
that arbitrary representatives of an ambient $L^2$ class
can be translated when $\nu$ is not right invariant.
Transport by $\mathcal J$ proves all assertions on
$\mathcal B_\sigma$. A nonzero compact xi-realizing
operator on that subspace consequently cannot belong to
the boost commutant.
\end{proof}

The orthogonal-block condition cannot be replaced by a
statement about the restriction to two Euclidean coordinate
directions. For example,
\[
 H=\begin{pmatrix}1&0&1/2\\0&-1&0\\1/2&0&1\end{pmatrix}
\]
has signature $(2,1)$ and restricts to $\operatorname{diag}(1,-1)$
on the first two coordinates, but their nontrivial boost,
extended by the identity on the third, changes the cross
terms. The source form has the required orthogonal
decomposition; \eqref{eq-boost-block} makes it explicit.

\section{Finite algebraic identities and Frobenius}

This section records the remaining finite statements, whose
spectral content is different from an infinite positive
Fredholm realization.

\begin{proposition}[An interlacing indicator determinant]
\label{proposition-interlacing-determinant}
Let $u_0>\cdots>u_{k-1}$ and
$\lambda_0>\cdots>\lambda_{n-1}$ be real, with $n\geq k\geq0$,
and suppose $u_i\ne\lambda_j$ for $0\leq i,j<k$.
For $C_{ij}=1_{\{u_i>\lambda_j\}}$, $0\leq i,j<k$,
the determinant is zero or one, and it is one exactly when
\[
 \lambda_i<u_i\quad(0\leq i<k),\qquad
 u_{i+1}<\lambda_i\quad(0\leq i<k-1).
\]
For $k=0$ the empty determinant is one and the conditions
are vacuous.
\end{proposition}

\begin{proof}
The empty case has the stated value by convention. Suppose
$k\geq1$.
Each row consists of some initial zeros followed by ones.
Let $\tau_i$ be the number of its initial zeros.
The decreasing $u_i$ imply
$0\leq\tau_0\leq\cdots\leq\tau_{k-1}\leq k$.
A row with $\tau_i=k$ is zero; equal thresholds give equal
rows. Otherwise nonzero determinant requires $k$ distinct
thresholds in $\{0,\ldots,k-1\}$, hence $\tau_i=i$.
Conversely these thresholds make $C$ upper triangular
with diagonal one. The condition $\tau_i=i$ means
$u_i>\lambda_i$ and, for $i\geq1$, $u_i<\lambda_{i-1}$;
no cross equality permits the strict form of the latter.
These are exactly the displayed interlacing inequalities.
\end{proof}

This indicator encoding agrees with the strict inequalities
in Alp\"oge's \texttt{InterlaceS}, but is a separate finite
matrix construction. The no-equality hypothesis matters:
the strict interlacing predicate and an indicator with a
strict sign need not agree on its boundary.

\begin{proposition}[The ordered highest-weight determinant]
\label{proposition-ordered-highest-weight}
Let $n\ge0$ be an integer, $A$ a nonzero unital complex algebra, and $u$ be
a central polynomial variable. For $E_{ij}\in A$ define
\[
 \qdet_E(u)=
 \sum_{\sigma\in S_n}\operatorname{sgn}(\sigma)
 \prod_{j=0}^{n-1}
 \bigl((u-j)\delta_{\sigma(j),j}+E_{\sigma(j),j}\bigr),
\]
where factors are ordered in increasing $j$.
This is monic of degree $n$, including $\qdet_E(u)=1$
at $n=0$. Let $M$ be a left $A$-module, $v\in M$, and
$\nu_0,\ldots,\nu_{n-1}\in\mathbb C$.
If $E_{aa}v=\nu_av$ and $E_{ab}v=0$ for $a<b$, then,
as an identity in the polynomial module $M[Y]$,
\begin{equation}\label{eq-highest-weight}
 \qdet_E\!\left(Y+\frac{n-1}{2}\right)v
 =\prod_{j=0}^{n-1}
 \left(Y+\nu_j+\frac{n-1}{2}-j\right)v .
\end{equation}
No Lie commutator identity is needed for this value.
No assertion of centrality in $A[u]$ is made.
\end{proposition}

\begin{proof}
Only the identity permutation can use the variable $u$
in every factor, so the leading coefficient is $1_A\ne0$.
This proves the degree assertion, with the empty-product
convention at $n=0$.
For a nonidentity permutation let $j$ be its largest moved
column. All indices greater than $j$ are fixed, and
permutativity then implies $\sigma(j)<j$.
In the left-module action, all factors to the right of
column $j$ act first; they are diagonal factors and act
on $v$ by scalar polynomials. The next factor is
$E_{\sigma(j),j}$, which annihilates $v$.
The entire nonidentity term is therefore zero.
The identity term acts by
$\prod_j(u-j+\nu_j)$, and the centered substitution gives
\eqref{eq-highest-weight}.
\end{proof}

The ordered definition and the highest-weight formula are
Alp\"oge's \texttt{QDetHW}; see the
\href{\originalsourceurl/Formalism/RealPlaceAnalysis/RealPlaceTaylor/QuantumDetHighestWeightHolds.lean\#L68-L106}{quantum highest-weight theorem, lines 68--106}
\citep{Alpoge2026OriginalLean}.
Its statement includes the matrix-unit commutator relation
$[E_{ab},E_{cd}]=\delta_{bc}E_{ad}-\delta_{ad}E_{cb}$.
The short triangular argument above records the slightly
weaker hypothesis needed for this specialization alone.

\begin{proposition}[The finite exterior formula and its limit]
\label{proposition-finite-exterior}
For an endomorphism $A$ of a finite-dimensional complex
space of dimension $d$,
\[
 \det(I-wA)=\sum_{j=0}^d(-w)^j\Tr(\Lambda^jA).
\]
A fixed finite matrix with polynomial entries has a
polynomial determinant, so neither such a determinant nor
a fixed scalar polynomial can equal $G$.
If positive finite-rank operators $A_N$ on one Hilbert
space converge in trace norm to $T$, then $T\geq0$ and
$\det(I-wA_N)\to\det(I-wT)$ locally uniformly.
\end{proposition}

\begin{proof}
The exterior formula is the elementary symmetric-function
form of the finite determinant: after triangularization,
the diagonal entries of $\Lambda^jA$ are the products of
$j$ distinct diagonal entries of $A$.
This is the finite endomorphism version of the
exterior-power operations of SGA~6, Expos\'e~V,
2.1--2.2.1 \citep{BerthelotSGA6V}.
The logarithmic power-sum relation is its equation (7.1.1).
The polynomial-entry assertion follows from the finite
Leibniz expansion. Since $G$ has infinitely many zeros
and $G(0)=1$, it is not such a polynomial.
Trace-norm convergence implies operator-norm convergence,
so $\langle v,Tv\rangle=\lim_N\langle v,A_Nv\rangle\geq0$,
and $T=T^*$ follows by the same norm limit.
The determinant conclusion is Theorem~A of the trace paper.
\end{proof}

The polynomial obstruction has a fixed-size hypothesis.
It does not rule out increasing-rank limits satisfying the
analytic criterion, or matrix entries which already contain
the nonpolynomial function under investigation.
The exterior identity and the analytic continuation theorem
are separate inputs.

\begin{proposition}[An elliptic Frobenius that cannot be positive]
\label{proposition-frobenius-nonpositive}
The projective curve
$E/\mathbb F_3$ defined by $y^2z=x^3-xz^2$, with
distinguished point $(0:1:0)$, is elliptic and has
$\#E(\mathbb F_3)=4$. Its degree-one zeta factor is
$P_1(T)=1+3T^2$. In a complex realization of the
degree-one Frobenius polynomial, the normalized Frobenius
has eigenvalues $i,-i$. No nonzero complex scalar multiple
of this Frobenius is positive for any positive Hilbert
inner product.
Write $E[n]=\ker([n]:E\to E)$ for its group scheme
of $n$-torsion. Then $E[3](\overline{\mathbb F}_3)=\{0\}$, whereas
the finite group scheme $E[3]$ has length nine. Thus
multiplication by four has one geometric fixed point,
with total fixed-point length nine.
\end{proposition}

\begin{proof}
On the affine chart $z=1$, the defining polynomial is
$f=y^2-x^3+x$, and $\partial f/\partial x=1$ in
characteristic three. Thus there is no affine singularity.
At $z=0$ the only projective point is $(0:1:0)$, where
the derivative with respect to $z$ of
$y^2z-x^3+xz^2$ is $y^2+2xz=1$.
These computations hold over the algebraic closure as well.
The curve is a smooth projective plane cubic. The
plane-curve formula, also after algebraic base change,
\citep[Tag 0BYD]{Stacks}
gives $H^0(E_{\overline{\mathbb F}_3},\mathcal O)
=\overline{\mathbb F}_3$, hence geometric connectedness.
Smooth components of a curve are disjoint, so this also
gives geometric integrality. The same formula gives genus
one; with the indicated rational point the curve is
elliptic. Its Weierstrass discriminant is $64=1$ in
$\mathbb F_3$, consistent with Tags 072J and 072T.

For $x=0,1,2$ one has $x^3-x=0$, and the unique solution
of $y^2=0$ is $y=0$. There are three affine points and
the one point at infinity. To compute a second extension
count, write $\mathbb F_9=\mathbb F_3[i]$, where $i^2=-1$.
For $x=a+bi$ one has $x^3-x=bi$. If $b=0$ there are
three choices of $x$ and one solution $y=0$ for each.
If $b=1$ or $-1$, both $i$ and $-i$ are nonzero squares:
$(1-i)^2=i$ and $(1+i)^2=-i$. Each of the six remaining
choices of $x$ therefore has two solutions for $y$.
Thus $\#E(\mathbb F_9)=3+12+1=16$.

The known curve trace formula
\citep[Tags 03V7--03V8]{Stacks} gives two degree-one
Frobenius eigenvalues $\alpha,\beta$ and
\[
 \alpha+\beta=1+3-4=0,\qquad
 \alpha^2+\beta^2=1+9-16=-6.
\]
Consequently $\alpha\beta=3$ and
$P_1(T)=(1-\alpha T)(1-\beta T)=1+3T^2$.
The characteristic polynomial is $X^2+3$, with roots
$i\sqrt3,-i\sqrt3$. Division by $\sqrt3$ gives $i,-i$.
Multiplying by any nonzero complex scalar leaves two
opposite nonzero eigenvalues. They cannot both be
nonnegative real, whereas every positive operator has
nonnegative real spectrum. Changing a positive inner
product cannot change those eigenvalues.

For the final assertion the curve trace formula gives,
for every $m\geq1$,
\[
 \#E(\mathbb F_{3^m})=
 \begin{cases}
 3^m+1,&m\text{ odd},\\
 3^m+1-2(-3)^{m/2},&m\text{ even}.
 \end{cases}
\]
Every number displayed is congruent to one modulo three.
A geometric point is defined over a finite extension,
so a nonzero geometric three-torsion point would make
one of these finite groups have order divisible by
three, a contradiction. The known multiplication-kernel
formula \citep[Tag 03RP(5), with $n=3$]{Stacks} gives
scheme length $3^2=9$ for $E[3]$, even
though it has only the identity as a geometric point.
The fixed-point scheme of $[4]$ is this kernel.
\end{proof}

The example is compatible with the Riemann hypothesis
over finite fields: the normalized eigenvalues have
absolute value one. Positivity is a different assertion,
and it does not follow from that absolute-value statement.
The length calculation also clarifies the wording of
\citet[Tag 03U2]{Stacks}: for $n\ne1$ the fixed-point
scheme of $[n]$ is $E[n-1]$, of length $(n-1)^2$.
That is its geometric-point cardinality when $n-1$
is invertible in the field; without that condition,
intersection multiplicity must be kept. The trace
formula itself already uses those multiplicities.

\begin{proposition}[Boundary conventions for multiplication]
\label{lemma-multiplication-boundaries}
For the elliptic curve $E$ above, the multiplication map
$[0]:E\to E$ is not finite. Thus the usual assertion
that $[d]$ is finite locally free of degree $d^{2\dim A}$
on an abelian variety requires $d\ne0$.
The equivalence between $A[n]$ being \'etale and $n$
being invertible in the field requires $\dim A>0$:
for the zero-dimensional abelian variety
$A=\operatorname{Spec}\mathbb F_3$, the group scheme
$A[3]$ is \'etale.
\end{proposition}

\begin{proof}
The fibre of the constant map $[0]$ over the identity
is the whole curve $E$, of dimension one; a finite
morphism has zero-dimensional fibres. For the second
assertion, $\operatorname{Spec}\mathbb F_3$ with its
unique group law is proper and geometrically integral,
so it is an abelian variety under
\citet[Tag 03RO]{Stacks}. Its multiplication map and
every group-scheme kernel are the one-point scheme.
The structure map of $A[3]=\operatorname{Spec}\mathbb F_3$
is the identity and is \'etale, although $3=0$ in the
field. The corrected general assertions are the usual
multiplication theorem of Tag 0BFG with $d\ne0$, and
Tag 0BFH, which explicitly assumes a nonzero abelian
variety. The latter hypothesis must also accompany
Tag 03RP(6). For negative $d$, the finite multiplication
assertion follows from its positive case by composing
with the inversion automorphism.
\end{proof}

\section{Results not yet established}

This section states exactly what is still needed to derive
the chosen xi determinant from the finite period expressions.
The positive constructions above and their obstructions
are proved results; the following arithmetic identification
is not asserted as a theorem.

Suppose one starts from a specified family of period
expressions, with their original representations, side
spaces, maps and signed coefficients. The rank-one
factorization proves positivity of each diagonal period
operator. Finite sums then give \eqref{eq-period-frame}
and \eqref{eq-frame-minors}. For this route to continue,
one must identify all these vectors in one Hilbert space
by compatible maps and prove
$\sum_jt_jd_j\|l_j(v_j)\|^2<\infty$.
That exact sum is necessary and sufficient for trace-norm
convergence of the positive partial sums.
The fixed-cutoff and finite-target arguments explain why
the original bounded family does not by itself perform
this limiting step.

Even when the trace-norm limit $A$ exists, the identity
$\det(I-wA)=G(w)$ needs arithmetic content.
One sufficient precise form would be equality of all
Fredholm coefficients with the Taylor coefficients of
$G$ at zero, with the trace-norm convergence already
established. For the signed period formula this entails
the complete identities \eqref{eq-needed-minors},
not merely positivity of formal degrees or agreement of
one trace. Theorem~D of the xi paper gives a positive
prime-weighted example whose logarithmic-derivative trace
is the intended one but whose determinant has the wrong
zero count. Thus that weaker condition has been tested
and fails.

Several possible interpretations have also been tested
directly. Open paths require the rank-one insertion in
Theorem~\ref{theorem-finite-paths}; the direct signed
scalar fails kernel positivity by
Theorem~\ref{theorem-signed-gram}; a fixed finite
determinant fails by polynomial degree; and the natural
boost fails by coefficient decay. Those arguments exclude
the stated identifications only.
The known Berezin transform gives a positive measure
operator with a fully specified determinant, but no
choice of its measure has been proved here to give $G$.

The common Bessel model does permit an alternative:
insert the xi-zero weights into the orthogonal
convolution projections. Theorem~\ref{theorem-common-convolution}
then gives the exact determinant, including multiplicities,
and its unconditional positivity. This proves a realization
after the spectrum is known; it leaves unresolved an
independent arithmetic determination of those weights.
The boost obstruction also shows that its compact
xi-realizing operator cannot commute with that natural
flow. A different action or a different arithmetic
construction is not excluded.

Alp\"oge's informal timeline leaves a separate source-identification
question \citep[pp.~3--4, items 1, 4 and 7; p.~3, n.~4]{Alpoge2026Announcement}.
Its symbols $W$ and $S$ and its named determinants do not specify
the corresponding matrices or formal declarations.
Proposition~\ref{proposition-interlacing-determinant} constructs
a zero-or-one selector, and
Theorems~\ref{theorem-period-frames}--\ref{theorem-common-convolution}
give precise period-operator constructions. The opened signed
Gram, ordered highest-weight, exterior-power, interlacing and
rank-one identities do not, by themselves, identify a unique
historical determinant behind each timeline entry.
The remaining task is that exact correspondence, with the
matrix, vector domains and normalizations specified; the
timeline's own qualification is preserved.

\section*{Method and availability}

\emph{Who proved and wrote what.} The mathematics and text are AI-produced by GPT-6 Astra
(OpenAI), ChatGPT Pro mode, on 29--30 November 2026.

\emph{Checks.} Separate statement-only reconstructions and subsequent
source-aware proof reviews were performed by the same
model. These are not checks by a different model or by
a human.
Before posting, on 30 November 2026, Claude Opus~5.5 (Anthropic) at effort max
read every proof and every page, opened the linked Lean statements in the
pinned source, and checked the citation of SGA~6 against the French edition
of the EGA, FGA and SGA site
\url{https://kokunoyumeto.github.io/ega-fga-sga/} and the Stacks tags at the Stacks project.

\emph{Versions 2 and 3.} This text comes from a review by GPT-6 Astra (OpenAI), ChatGPT Pro mode, on
2 December 2026, which discharges the zeta zero-location premises in the
convolution and pure-point conclusions while preserving all analytic
Bessel and decay assumptions; a separate instance checked the
arithmetic implication. On 5 December 2026 Claude Opus~5.5 (Anthropic) at effort max read that
review and its change note, including the review's proofs of the changed arithmetic conclusions.

\emph{The rewrite of 5 December.} On 5 December 2026 Claude Fable~5.2 (Anthropic) at effort max rewrote the abstract, the opening of Section~1 and this note, and Claude Opus~5.5 (Anthropic) at effort max checked the new sentences against the statements; no statement or proof was changed. No human has checked this paper.
The cited original Lean development and its external
verification reports are credited separately; they do
not constitute a formal verification of this paper.

\emph{Version 3.} Version~2 of this record, a short notice pointing to the second version of the xi
paper, was withdrawn before publication, so this text is version~3. On 6 December 2026 Claude Opus~5.5
(Anthropic) at effort max replaced the internal series labels by references to the trace paper and the
xi paper, gave the paper a title that states its results, added the short outlines before the proofs
of Theorems~\ref{theorem-signed-gram}, \ref{theorem-berezin-measure} and~\ref{theorem-common-convolution},
and read the text in full; no statement or proof was changed. The results of this paper also appear, joined with those of the xi paper, in the
second version of the xi paper.

\emph{Records.} Our text is dedicated to the public domain under
CC0~1.0. The \emph{Finite period and kernel checks}
program, exact outputs, source-reading scopes and
mathematical check records are in the
\href{\workbenchurl}{schemes and moduli workbench}.
The permanent record address is
\href{\recordurl}{mathematics-workbenches}.
External publications and source texts are cited rather
than copied into that workbench.

\end{document}